\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,top=1.02in,bottom=1.03in,headheight=15pt,headsep=17pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr,pict2e}
\usepackage{hyperref}
\definecolor{link}{HTML}{14566A}
\hypersetup{pdftitle={The lifetime of a quantum memory under independent dephasing},
  pdfauthor={Aiden Smith},pdfsubject={Quantum information and error correction},
  pdfkeywords={quantum memory, dephasing, quantum error correction, population recovery},
  colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{F_{\star}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\rec}{\mathcal R}
\newcommand{\Noise}{\mathcal N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Sep}{\operatorname{Sep}}
\newcommand{\bin}{D_{\mathrm{bin}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{The lifetime of a quantum memory under independent dephasing}
\author{Aiden Smith}
\date{December 27, 2026}

\begin{document}
\makeatletter
\begin{center}
  {\LARGE\bfseries The lifetime of a quantum memory\\[3pt]under independent dephasing\par}
  \vspace{12pt}
  {\large\@author\par}
  \vspace{4pt}
  {\small\@date\par}
\end{center}
\makeatother
\thispagestyle{plain}
\begin{abstract}
A phase flip leaves a blank qubit in the state $\ket{0}$ intact. How long
can a quantum memory last if all its blank qubits must be supplied at the
start? We prove that $n$ physical qubits can preserve one half of a Bell
pair for $\Theta(n/\log n)$ rounds at any fixed target overlap strictly
between $1/2$ and $1$. Phase flips act independently on every qubit in
every round, at a fixed probability strictly between zero and one half.
The upper bound allows arbitrary global unitaries between rounds. Its
key step bounds the information that a new noise environment gains about
the reference in terms of the coherence of the memory alone. We prove
this bound using quantum recovery, symmetric extensions and an
interpolation argument from lossy population recovery. For $k$ logical
qubits stored for $T$ rounds, the minimum initial width at joint
entanglement infidelity at most $\eps$ is $\Theta(T[k+\log(T/\eps)])$,
uniformly for $0<\eps\le\eps_0<1/2$. We also determine,
up to constant factors, how ideal resets trade off against initial width.
\end{abstract}

\section{Introduction}\label{sec:intro}
A device subject only to phase flips can keep a classical bit forever.
It can also store a supply of blank qubits indefinitely. These facts
make dephasing a useful test of what it costs to preserve a quantum
state. The device can move the state to new carriers, keep old error
records, or rearrange the entire memory after every round. Can it
use its initial supply of qubits at a constant rate and thereby store
one qubit for a time proportional to its size?

Ben-Or, Gottesman and Hassidim posed this question in
\emph{Quantum Refrigerator}~\cite{BGH}. They described a storage
strategy on the scale of $n/\log n$ rounds. Their Theorem~5.2 gives
a cubic upper bound on the time to approach the set of separable
states in Hilbert--Schmidt norm. They asked whether the storage
strategy or the upper bound could be improved.

We show that the logarithmic cost is necessary. An elementary code
already illustrates why it arises. Protect a qubit with a repetition
code in the $X$ basis, correct after each round, and keep the error
record. To make the probability of a failed correction of order $1/T$,
one can take a block of order $\log T$ qubits. This uses order
$T\log T$ qubits in total. The main issue is to prove that a device
which never explicitly corrects errors, never measures a syndrome,
and needs to return the state only once must pay the same asymptotic
cost.

\subsection{Model and main result}\label{sec:model}
All systems are finite dimensional. Logarithms are to base two unless
written $\ln$. The memory $A$ consists of $n$ qubits, including the input
and all auxiliary registers. One input qubit is initially maximally
entangled with an inaccessible reference $R$. The remaining qubits
can start in any fixed state independent of the input. In each of $T$
rounds, an arbitrary unitary on $A$ is followed by the channel
$\mathcal P_p^{\otimes n}$, where
\[
 \mathcal P_p(\rho)=(1-p)\rho+pZ\rho Z,\qquad
 Z=\proj{0}-\proj{1}.
\]
The noise is independent across qubits and rounds. No ancillary system,
external log or returning environment is available during storage. A
final quantum channel on $A$ produces a qubit $B$. We measure success
by the Bell overlap
\[
 F=\bra{\Phi}\rho_{RB}\ket{\Phi},\qquad
 \ket{\Phi}=(\ket{00}+\ket{11})/\sqrt{2}.
\]
Thus $F$ is a probability. Any separable state has $F\leq 1/2$.

Write $n_{\min}(T,k,\eps)$ for the minimum width that attains overlap
at least $1-\eps$ with $k$ Bell pairs jointly when $k$ input qubits
are stored. For one input let $T_{\max}(n,\F)$ be the largest number
of rounds attainable at overlap at least $\F$.

\begin{theorem}[Lifetime and initial width]\label{thm:main}
Fix $0<p<1/2$. For every fixed $1/2<\F<1$,
\begin{equation}\label{eq:lifetime}
 T_{\max}(n,\F)=\Theta_{p,\F}\!\left(\frac{n}{\log n}\right).
\end{equation}
More generally, fix $0<\eps_0<1/2$. Uniformly for integers $T,k\geq1$
and $0<\eps\leq\eps_0$,
\begin{equation}\label{eq:width}
 n_{\min}(T,k,\eps)=
 \Theta_{p,\eps_0}\!\left(T\left[k+\log(T/\eps)\right]\right).
\end{equation}
\end{theorem}

For $1/2<p<1$, one can absorb a known $Z$ on every wire into the
following unitary or the decoder and replace $p$ by $1-p$.
At $p=0,1$ the noise is reversible. At $p=1/2$ the first layer completely
dephases the memory and breaks all entanglement with $R$.
Throughout the proof take $0<p<1/2$ and write $q=2p$.

The resource in~\eqref{eq:width} counts each physical qubit once.
The width includes qubits that wait in the state $\ket{0}$ until late
in the protocol. Section~\ref{sec:resets} allows a separate budget for
resets. Appendix~\ref{app:local} treats bounded gate sizes during storage
with ideal encoding and readout.

\subsection{Why a logarithm is unavoidable}\label{sec:idea}
Before a noise layer, let $C$ be the entropy increase that complete
dephasing would cause in the memory alone. A layer of partial dephasing
increases the memory entropy by at least $qC$. A large value of $C$
therefore uses up space in the memory. What prevents the device from
keeping $C$ small throughout?

Consider all environments that have interacted with the memory. Together
they can have at most two bits of mutual information with a one-qubit
reference. We show that, while the qubit is still recoverable, each new
environment gains at least $a2^{-bC}$ bits about the reference, conditional
on all earlier environments. The positive constants $a,b$ depend on the
noise and the target overlap alone. Consequently, keeping the average
gain at or below $2/T$ requires order $\log T$ coherence on average. There
is only room for $n$ bits of entropy increase.

The difficulty is the conditioning. The old environments can be
arbitrarily large and can already know a great deal about the
internal state of the device. We will compare what they can reconstruct
from a partially revealed basis string with what they could reconstruct
from the entire string. This comparison is independent of their dimension.

\subsection{Relation to previous bounds}
Entropy arguments for noisy reversible computation go back to
Aharonov, Ben-Or, Impagliazzo and Nisan~\cite{ABIN}. Pastawski
et al.~\cite{PKSC} studied the lifetime of quantum memories under
depolarization and discussed the role of stored ancillas under
dephasing. Ben-Or, Gottesman and Hassidim~\cite{BGH} distinguished
dephasing from both depolarizing and cooling noise. We address the
storage question in their concluding discussion.
Section~\ref{sec:distance} also treats the distance of the entire
physical memory and reference from separable states, before decoding.

With fresh qubits available, Fawzi, M\"uller-Hermes and
Shayeghi~\cite{FMS} obtained a lower bound on the physical width of
fault-tolerant computations. Bharti, Haug and Tanggara~\cite{BHT}
give a logarithmic contribution to cumulative circuit size, shared
among the logical qubits. Their layerwise cost sums physical widths
over time. A device of width $n$ used for $T$ layers has layerwise
cost $nT$. A bound of order $T\log T$ on that cost forces width of
order at least $\log T$. Here we bound the initial supply itself.

Baumann, Stein and Linnhoff-Popien~\cite{BSL} relate the fresh-qubit
rate to the duration of reservoir memory under a local depolarizing
component. Their analysis explicitly distinguishes pure dephasing,
under which a classical bit is stable. Our obstruction in this setting
uses the requirement to preserve entanglement.

\section{Entropy and information leakage}\label{sec:budgets}
We first treat one logical qubit. Write $S$ for von Neumann entropy,
$H$ for Shannon entropy and $D$ for quantum relative entropy, all in
bits. Let $\Delta_i$ remove the off-diagonal blocks in the computational
basis of qubit $i$, and let $\Delta_A=\prod_i\Delta_i$. Each map is
understood to act trivially on any spectator system $U$.
For a joint state $\rho_{UA}$ put
\[
 C_{UA}(\rho)=S(\Delta_A\rho)-S(\rho)=D(\rho\Vert\Delta_A\rho).
\]
The last equality follows by taking the trace against the block-diagonal
operator $\log(\Delta_A\rho)$ on its support. We write $C_A$ when no
spectator is retained.

\begin{lemma}[Entropy increase]\label{lem:entropy}
With $\Noise=\mathcal P_p^{\otimes n}$,
\[
 S((\id_U\otimes\Noise)\rho)-S(\rho)\ \geq\ q C_{UA}(\rho).
\]
\end{lemma}
\begin{proof}
Write $\Noise=\prod_i[(1-q)\id+q\Delta_i]$. Equivalently, select each
site independently with probability $q$ and fully dephase the selected
sites. Entropy concavity bounds the output entropy below by the
average entropy in this description.

Fix a selected set and apply its dephasings in increasing order.
At a selected site $i$, if $\sigma$ is the state so far, the entropy
increase is $D(\sigma\Vert\Delta_i\sigma)$. Apply all skipped
dephasings with index below $i$ to both arguments. By commutation
and data processing, the increase is at least
\[
 D(\Delta_{<i}\rho\Vert\Delta_{\le i}\rho)
   = S(\Delta_{\le i}\rho)-S(\Delta_{<i}\rho).
\]
This lower bound is independent of the selected set. Multiply by the
inclusion probability $q$ and sum over $i$. The sum telescopes.
\end{proof}

Let $C_t=C_A(\rho_{A,t})$ immediately before noise layer $t$. Since
unitaries preserve the entropy of $A$, Lemma~\ref{lem:entropy} gives
\begin{equation}\label{eq:cap}
 q\sum_{t=1}^T C_t\leq n-S(A_{\rm in})\leq n.
\end{equation}
Purify the initial state, placing any purification of the auxiliary
qubits in an inaccessible register $E_0$. Dilate layer $t$ isometrically
with a fresh environment $D_t$ and write $E_t=E_{t-1}D_t$. Define
\begin{equation}\label{eq:leak}
 \ell_t= I(R:D_t\mid E_{t-1})
       = I(R:E_t)-I(R:E_{t-1}).
\end{equation}
The mutual information with older environments is unchanged by
operations on $A$. The chain rule and $S(R)=1$ give
\begin{equation}\label{eq:leaksum}
 \sum_{t=1}^T\ell_t\le I(R:E_T)\le 2.
\end{equation}

\begin{theorem}[Leakage in one round]\label{thm:leak}
Suppose a channel on the memory before a given noise layer can
produce a qubit with Bell overlap at least $\F>1/2$ with $R$.
There exist $a,b>0$ depending only on $p,\F$ such that
\begin{equation}\label{eq:key}
                \ell_t\ge a\,2^{-b C_t}.
\end{equation}
The bound is uniform in the number of physical qubits and the
dimension of the earlier environments.
\end{theorem}

If the terminal overlap is at least $\F$, the remaining protocol,
including the layer in question, is one such channel at every step.
We give the short consequence of the theorem first.
By convexity of $x\mapsto 2^{-bx}$ and~\eqref{eq:cap}--\eqref{eq:leaksum},
\begin{equation}\label{eq:jensen}
 2\ \geq\ \sum_t\ell_t\ \geq\
 aT\,2^{-b(\sum_t C_t)/T}\ \geq\ aT\,2^{-bn/(qT)} .
\end{equation}
Thus $n\ge (q/b)T\log(aT/2)$. This gives the upper bound in
\eqref{eq:lifetime}. Indeed, either $T\le\sqrt n$ or
$\log T\ge(\log n)/2$. We return to the dependence on the error and to
the matching code in Section~\ref{sec:single}.

\section{Proof of the one-round leakage bound}\label{sec:proof}
Suppress the time index. Write $E$ for the earlier environments and
$D_{\rm new}$ for the new one. In the computational basis of $A$ the
incoming purification has the form
\begin{equation}\label{eq:pur}
 \ket{\Psi}_{ARE}=\sum_x \sqrt{p_x}\ket{x}_A\ket{u_x}_{RE},
 \qquad P_x=\proj{u_x},\quad
 \omega_x=\tr_R P_x,\quad \tau=\sum_x p_xP_x.
\end{equation}
We omit strings of probability zero. The vectors $u_x$ are normalized
and need not be orthogonal. If $X$ has distribution $(p_x)$, purity
implies
\begin{equation}\label{eq:C}
 C=C_A(\rho_A)=H(X)-S(\tau).
\end{equation}

We need three facts. First, small leakage implies that a single
channel on $E$ reconstructs the conditional states well when only
a random subset of the bits of $X$ is revealed. Second, no such channel
can pass a certain test with high probability when all the bits are
revealed. Finally, the cost of comparing the two experiments is
controlled by~\eqref{eq:C}. This last step will use a spectral cutoff
followed by an interpolation argument.

\subsection{Partial strings and a common recovery channel}
For each physical qubit take the isometry
\begin{equation}\label{eq:flags}
 \ket{i}\ \longmapsto\
 \ket{i}\bigl(\sqrt{1-q}\ket{*}+\sqrt q\ket{i}\bigr),\qquad i=0,1,
\end{equation}
where $\ket{*},\ket{0},\ket{1}$ are orthonormal environment states.
The two possible environment vectors have inner product $1-q=1-2p$,
which is exactly the multiplier on off-diagonal entries under a phase
flip of probability $p$.

Imagine measuring each environment in this three-state basis. The
outcome $Y$ reveals each bit independently with probability $q$ and
puts a star at every other position. This measurement is used only
in the proof. The controller never sees $Y$. With $W(y\mid x)$ the
corresponding erasure probabilities, tracing out $A$ gives
\[
 \rho_{YRE}=\sum_{y,x} W(y\mid x)p_x\proj{y}\otimes P_x,
 \qquad I(Y:R\mid E)\le I(D_{\rm new}:R\mid E)=\ell .
\]
The inequality is data processing on $D_{\rm new}$.

By the recovery theorem of Fawzi and Renner~\cite[Theorem~5.1]{FR},
there is a channel $\rec:E\to RE$ for which
$(\id_Y\otimes\rec)(\rho_{YE})$ has root fidelity at least
$2^{-I(Y:R\mid E)/2}$ with $\rho_{YRE}$. Here root fidelity means
$\norm{\sqrt{\rho}\sqrt{\sigma}}_1$. Set
\[
 A_x=p_x[P_x-\rec(\omega_x)],\qquad A'_y=\sum_x W(y\mid x)A_x.
\]
The same channel $\rec$ occurs in every summand. In particular, it
cannot be chosen separately for different erasure patterns. Since
the output states are block diagonal in $Y$, their trace norm
difference is the sum of the block trace norms. The
fidelity--trace distance inequality~\cite{FvdG} gives
\begin{equation}\label{eq:eta}
 \eta:=\sum_y\norm{A'_y}_1
 \le 2\sqrt{1-2^{-\ell}}\le 2\sqrt{(\ln 2)\ell},
 \qquad \norm{A_x}_1\le 2p_x .
\end{equation}

\subsection{Complete strings and a symmetric extension}\label{sec:extension}
Knowing $x$ allows a test of whether a reconstructed state lies along
the particular vector $u_x$. We show that every recovery channel acting on $E$ alone
must fail this test with a probability bounded away from zero. The point
is to control the original superposition in~\eqref{eq:pur}, including
the relative phases between strings.

\begin{lemma}\label{lem:full}
Let $r=\F-1/2$, $s=\lceil1/r\rceil$ and $d=r^2/(8s^2)$. Under the
hypothesis of Theorem~\ref{thm:leak}, every channel $\rec:E\to RE$
satisfies
\begin{equation}\label{eq:d}
 D_0:=\sum_x\tr(P_x A_x)
      =\sum_xp_x[1-\tr(P_x\rec(\omega_x))]\ \ge d .
\end{equation}
\end{lemma}
\begin{proof}
We use the connection between repeated recovery and symmetric
extensions~\cite{FR,LW}. Call the original reference $R_0$. Take a
Stinespring isometry $V:E\to R_1 E G_1$ of $\rec$. For each $x$,
project $(I\otimes V)\ket{u_x}_{R_0E}$ onto $\ket{u_x}_{R_1E}$.
The resulting vector on $R_0G_1$ has squared norm
$f_x=\tr(P_x\rec(\omega_x))$. Normalize it to $\ket{v_x}$,
choosing an arbitrary unit vector if $f_x=0$. This fixes the phase
whenever $f_x>0$ and gives
\[
 \norm{(I\otimes V)\ket{u_x}_{R_0E}
        -\ket{u_x}_{R_1E}\ket{v_x}_{R_0G_1}}^2
      =2-2\sqrt{f_x}\le 2(1-f_x).
\]

Apply the same $V$ to the remaining $E$ a total of $s$ times, keeping
every output. The resulting vector differs in Hilbert space norm by
at most $s\sqrt{2D_0}$ from
\begin{equation}\label{eq:Omega}
 \ket{\Omega_s}=\sum_x\sqrt{p_x}\ket{x}_A\ket{u_x}_{R_s E}
                  \bigotimes_{i=1}^{s}\ket{v_x}_{R_{i-1}G_i}.
\end{equation}
To verify this, define $\Omega_j$ by the same formula with $j$
iterations, starting with $\Omega_0=\Psi$. Orthogonality of the
vectors $\ket{x}_A$ gives
$\norm{V\Omega_{j-1}-\Omega_j}^2\le2D_0$ with identities on the
untouched registers understood. The isometry preserves the errors
already accumulated, so the triangle inequality gives the stated bound.

The exact iterations act only on $E$ and leave $R_0A$ unchanged.
The decoder in the hypothesis therefore still achieves overlap at
least $\F$ with $R_0$. Trace distance, defined as half the trace norm
of the difference, is at most the vector norm error for pure states.
On $\Omega_s$ this decoder achieves overlap at least
$\F-s\sqrt{2D_0}$ with $R_0$. The $s$ pairs $R_{i-1}G_i$ in
\eqref{eq:Omega} are permutation symmetric. Hence the same lower bound
holds for each of $R_0,\ldots,R_{s-1}$ with the single output $B$.
The last reference $R_s$ is excluded.

For completeness, the sum of the $s$ Bell projectors on $R_i B$
has operator norm at most $(s+1)/2$~\cite{JV}. Let $U_i$ insert
$\ket{\Phi}$ on $R_i B$ while preserving the other references.
The sum is $UU^\dagger$ for the block row $U=(U_0,\ldots,U_{s-1})$.
The diagonal blocks of $U^\dagger U$ are identities. For $i\ne j$,
contracting the two Bell vectors gives $U_i^\dagger U_j$ equal to
one half times a relabeling of registers. For any block vector
$(w_i)_i$, the quadratic form is thus at most
$\sum_i\norm{w_i}^2+\tfrac12\sum_{i\ne j}\norm{w_i}\norm{w_j}$,
which is at most $\tfrac{s+1}{2}\sum_i\norm{w_i}^2$.
It follows that
\[
 \F\leq \tfrac12+\tfrac1{2s}+s\sqrt{2D_0}.
\]
Using $1/s\le r$ proves~\eqref{eq:d}.
\end{proof}

\subsection{A spectral cutoff independent of the memory size}
The tests $P_x$ in~\eqref{eq:d} overlap. Bounding their sum by the
number of strings would introduce a factor $2^n$ and lose the
desired estimate. Instead we discard a small part of each conditional
vector and control the sum by the coherence $C$.

\begin{lemma}\label{lem:filter}
If $D_0\ge d>0$ and $\norm{A_x}_1\le 2p_x$, let
$\log L=64(C+1)/d^2$. There are positive operators $M_x$ such that
\begin{equation}\label{eq:M}
 \sum_x\tr(M_x A_x)\ge d/2,\qquad \sum_x M_x\le 4L I .
\end{equation}
\end{lemma}
\begin{proof}
Write $\tau=\sum_j\lambda_j\proj{j}$ on its support and give
$(x,j)$ probability $p_x|\langle j|u_x\rangle|^2$.
The marginal distributions are $(p_x)$ and $(\lambda_j)$.
Consequently
\[
 \E\log(\lambda_j/p_x)=C,\qquad
 \E(p_x/\lambda_j)=\sum_xp_x^2\bra{u_x}\tau^{-1}\ket{u_x}\le1 .
\]
For the inequality, conjugate $\tau\ge p_xP_x$ by $\tau^{-1/2}$ on
the support. Since $(\log v)_+\le v$ for $v>0$, the negative part
of $\log(\lambda_j/p_x)$ has expectation at most one. Its positive
part therefore has expectation at most $C+1$.

For each integer $h\ge0$, group the strings into bins and define
spectral projections by
\[
 B_h=\{x:2^{-h-1}<p_x\le 2^{-h}\},\qquad
 Q_h=\mathbf 1_{\{\tau\le L2^{-h}\}} .
\]
For $x\in B_h$, put $M_x=Q_hP_xQ_h$ and
$w_x=\norm{(I-Q_h)\ket{u_x}}^2$. Each discarded component has
$\lambda_j/p_x>L$. Markov's inequality gives
\[
  \sum_xp_x w_x\le \frac{C+1}{\log L}=\frac{d^2}{64}.
\]
Expanding $P_x-Q_hP_xQ_h$ as $(I-Q_h)P_x+Q_hP_x(I-Q_h)$ gives
$\norm{P_x-M_x}_\infty\le2\sqrt{w_x}$. By Cauchy--Schwarz,
\[
 \sum_x\tr(M_x A_x)\ge d-4\sum_xp_x\sqrt{w_x}
 \ge d-4\sqrt{\sum_xp_x w_x}\ge d/2 .
\]
In each bin, $\sum_{x\in B_h}M_x\le2^{h+1}Q_h\tau Q_h$.
At an eigenvalue $\lambda>0$ of $\tau$, the sum of these upper bounds
is at most $\sum_{h:\,2^h\le L/\lambda}2^{h+1}\lambda\le4L$.
They vanish off the support. This proves the second claim.
\end{proof}

\subsection{Interpolating from partial strings to complete strings}
We adapt the erasure-channel argument of
Polyanskiy, Suresh and Wu~\cite[Proposition~9]{PSW} and
De, O'Donnell and Servedio~\cite[Section~4]{DOS}.
Flammia and O'Donnell~\cite{FO} previously used population recovery to estimate Pauli error rates. In classical population recovery the aim is to estimate the mass of a
specific string from samples with missing coordinates. Here the
coefficients can have either sign, and each test depends on the string.

Let $d_H$ be Hamming distance. Form the polynomial
\begin{equation}\label{eq:poly}
 f(z)=\sum_{x,u}\tr(M_x A_u)z^{d_H(x,u)} .
\end{equation}
At $z=0$ only the matching strings survive. For any Hermitian $H$,
$- |H|\le H\le |H|$ implies
$\sum_x|\tr(M_x H)|\le4L\norm H_1$. By~\eqref{eq:eta} and
\eqref{eq:M} we have
\begin{equation}\label{eq:large}
 f(0)\ge d/2,\qquad \sup_{|z|\le1}|f(z)|\le 8L .
\end{equation}

For a partial string $y$, let $m(x,y)$ count mismatches with $x$
only at the revealed positions. Each disagreement between $x$ and
$u$ contributes $1$ if erased and $z$ if revealed. For instance,
two disagreements give the factor $(1-q)^2+2q(1-q)z+q^2z^2$.
In general independence gives
\[
 \sum_y W(y\mid u) z^{m(x,y)}=(1-q+qz)^{d_H(x,u)} .
\]
Thus the very same polynomial on a smaller disk is controlled by
the partial-string discrepancies in~\eqref{eq:eta}.
\begin{equation}\label{eq:small}
 f(1-q+qz)=\sum_{x,y}\tr(M_x A'_y)z^{m(x,y)},\qquad
 \sup_{|z|\le1}|f(1-q+qz)|\le4L\eta .
\end{equation}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:leak}]
Put $\alpha=\min\{1,q/(1-q)\}$. If $q\ge1/2$, the smaller disk in
\eqref{eq:small} contains zero. If $q<1/2$, the map
$w=(1+z)/(1-z)$ sends the unit disk to $\operatorname{Re}w>0$,
the smaller disk to $\operatorname{Re}w>(1-q)/q$, and zero to $1$.
Apply Hadamard's three-lines theorem to the bounded analytic
function $f((w-1)/(w+1))$ in the strip between those two boundaries.
In both cases,
\[
 d/2\le |f(0)|\le (8L)^{1-\alpha}(4L\eta)^\alpha
        \le 8L[(\ln 2)\ell]^{\alpha/2}.
\]
Substitute $\log L=64(C+1)/d^2$ and rearrange. This proves
\eqref{eq:key} with
\begin{equation}\label{eq:constants}
 b=\frac{128}{\alpha d^2},\qquad
 a=\frac{(d/16)^{2/\alpha}\,2^{-b}}{\ln 2}.
\end{equation}
\end{proof}

The constants serve to make the dimension independence explicit.
For example, $p=0.1$ and $\F=0.9$ give $b=103{,}680{,}000$.
The resulting converse is an asymptotic estimate and gives very
weak bounds at practical block sizes.

\section{One qubit at a prescribed accuracy}\label{sec:single}
\subsection{The lower bound on width}
Fix $\F=1-\eps_0$ with $0<\eps_0<1/2$ and suppose
$F\ge1-\eps$ for $0<\eps\le\eps_0$. We can improve the bound of
two bits in~\eqref{eq:leaksum} when $F$ is near one. Just before
decoding, purity gives $I(R:E_T)+I(R:A)=2$. The decoder acts
only on $A$, so
\[
 \sum_t\ell_t\le 2-I(R:B).
\]
Consider the Bell test applied to $\rho_{RB}$ and to
$\rho_R\otimes\rho_B$. The second state passes with probability
$1/4$ because $\rho_R=I/2$. Denote binary relative entropy by
$\bin$ and binary entropy by $h_2$. Applying data processing to the
relative entropy defining $I(R:B)$ gives
\[
 I(R:B)\ge\bin(F\Vert 1/4)
 =2-h_2(1-F)-(1-F)\log 3
 \ge 2-h_2(\eps)-\eps\log 3 .
\]
Replacing the left hand side of~\eqref{eq:jensen} by this improved
leakage budget yields
\begin{equation}\label{eq:uniform}
 n\ge \frac{qT}{b}\log\!\left(
        \frac{aT}{h_2(\eps)+\eps\log 3}\right).
\end{equation}
Since $h_2(\eps)+\eps\log 3=O(\sqrt{\eps})$, the logarithm in
\eqref{eq:uniform} is at least $\tfrac12\log(T/\eps)-O_{p,\eps_0}(1)$.
This proves the lower bound $\Omega_{p,\eps_0}(T\log(T/\eps))$
as $T/\eps$ grows. For bounded $T/\eps$ the trivial bound $n\ge1$
suffices after adjusting the constant.

\subsection{A reversible repetition code}\label{sec:repetition}
For one logical qubit a direct construction gives the matching upper
bound. Let $m$ be odd. Encode $\ket0$ as $\ket{+}^{\otimes m}$ and
$\ket1$ as $\ket{-}^{\otimes m}$, where
$\ket{\pm}=(\ket0\pm\ket1)/\sqrt2$. A phase flip toggles a bit in
the $X$ basis without introducing a relative phase.

Pair every string $y$ of weight less than $m/2$ with its bitwise
complement $\bar y$. Assign the pairs distinct $(m-1)$-bit labels
$s(y)$. Define the decoder on a basis by
\[
 \ket{y}_X\longmapsto\ket0\ket{s(y)},\qquad
 \ket{\bar y}_X\longmapsto\ket1\ket{s(y)} .
\]
This is a unitary change of basis. For example, with $m=3$ a flip
on the first qubit changes the strings $000,111$ to $100,011$.
They still belong to the same pair, so decoding assigns them the
same label. An arbitrary superposition survives. A majority of flips
swaps the two logical amplitudes.

After each round except the last, decode and re-encode with $m-1$
unused blanks. These operations form one allowed unitary. The old
labels remain in the memory. They and the unused blanks are stable
in the computational basis. Counting the first encoding, the initial
width is exactly
\[
                         n=1+T(m-1).
\]
The probability of a majority of flips in one round is at most
$\exp[-2m(1/2-p)^2]$ by Hoeffding's inequality~\cite{Hoeffding}.
Choose the smallest odd $m\ge3$ with
$2m(1/2-p)^2\ge\ln(T/\eps)$. A union bound gives infidelity at most
$\eps$. This proves~\eqref{eq:width} for $k=1$ and completes
\eqref{eq:lifetime}, since $T$ of order $n/\log n$ fits for a
sufficiently small constant at fixed error.

For a finite example, $p=0.10$, $m=19$ and $T=1000$ use $18{,}001$
initial qubits. With $e=\Prob(\mathrm{Bin}(m,p)>m/2)$, a logical
error occurs exactly when an odd number of rounds have a majority
of flips. The resulting Bell overlap is
$[1+(1-2e)^T]/2\simeq 0.99609$. This is an achievable example.
We make no claim of optimality of its finite width.

\section{Sharing the redundancy across a register}\label{sec:many}
We now prove~\eqref{eq:width} for all $k$. Write
$\ket{\Phi_k}=\ket{\Phi}^{\otimes k}$ and let $F_k$ be the joint
overlap with this state. The target is $F_k\ge1-\eps$.
The logarithmic term in the initial width can be shared by all $k$
logical qubits when they are encoded together.

\subsection{Two lower bounds}
Each individual reference pair passes its Bell test with probability
at least $F_k$, since the joint projector is bounded above by each
individual projector tensored with the identity. Tracing out the other
references leaves their input halves in a fixed mixed state independent
of the chosen input. The one-qubit converse therefore gives
$n=\Omega(T\log(T/\eps))$.

For the other bound, retain all $k$ references, collectively called $R$.
This time use the coherence $C_{RA,t}$ of the joint state under
dephasing of $A$ alone. Lemma~\ref{lem:entropy} gives
\[
                     q\sum_t C_{RA,t}\le n+k .
\]
Apply the remaining protocol and the joint Bell test to both
arguments of $D(\rho_{RA,t}\Vert\Delta_A\rho_{RA,t})$. Complete
dephasing makes the second state separable across $R:A$. No subsequent
operation on $A$ can make it pass the joint test with probability
greater than $2^{-k}$. This last fact follows by Cauchy--Schwarz on
pure product states and convexity. Hence
\[
 C_{RA,t}\ge\bin(1-\eps\Vert 2^{-k})
       \ge c_{\eps_0} k,\qquad
 c_{\eps_0}=\min\{1-h_2(\eps_0),\,1/2-\eps_0\}>0.
\]
For $k=1$ use $\bin(1-\eps\Vert1/2)=1-h_2(\eps)$.
For $k\ge2$ the divergence is at least $(1-\eps)k-1$.
Since the input fits in the memory, $k\le n$. Thus
$n\ge(q c_{\eps_0}/2)Tk$. Combining the two bounds proves the lower
bound in~\eqref{eq:width}.

\subsection{One code for the entire register}
Fix $p<\theta<1/2$. We need a binary linear code of length $m$
and dimension $k$ with block error probability at most $\eps/T$ on
the binary symmetric channel with crossover probability $p$. We
include the short random coding argument to give the uniform dependence
on all parameters.

Choose a uniformly random full-rank $(m-k)\times m$ parity-check
matrix $H$ over $\mathbb F_2$. Its kernel is a uniform $k$-dimensional
subspace. For every nonzero $v$,
\[
        \Prob(Hv=0)=\frac{2^k-1}{2^m-1}\le 2^{k-m}.
\]
For each syndrome $s$, select a minimum-weight representative $e_s$,
breaking ties by a fixed order. If the actual error $e$ has weight
at most $m\theta$, a decoding failure requires another vector of
weight at most $m\theta$ with the same syndrome. The ball of that
radius contains at most $2^{m h_2(\theta)}$ strings. Indeed, each
such string has probability at least $2^{-m h_2(\theta)}$ under
independent Bernoulli variables of parameter $\theta$.
Hoeffding's inequality and a union bound give an average failure
probability at most
\[
        \exp[-2m(\theta-p)^2]+2^{k-m[1-h_2(\theta)]}.
\]
Taking $m$ to be the ceiling of
\begin{equation}\label{eq:m}
 \max\left\{\frac{\ln(2T/\eps)}{2(\theta-p)^2},
       \frac{k+\log(2T/\eps)}{1-h_2(\theta)}\right\}
\end{equation}
makes this at most $\eps/T$. Fix a code doing at least as well.

Let $G$ be a linear isomorphism from $\mathbb F_2^k$ to $\ker H$.
Encode $\ket{u}$ as $\ket{Gu}_X$. Every string $y$ has a unique
decomposition $y=Gu'+e_s$ with $s=Hy$. The map
\[
                    \ket y_X\longmapsto\ket{u'}\ket{s}
\]
is unitary. On a given error branch $s=He$ is independent of $u$.
Whenever $e_s=e$, the entire input superposition, with all its
reference correlations, is recovered. With $m-k$ new blanks from
the initial supply for each re-encoding, the width is $k+T(m-k)$.
The union bound over rounds proves the upper bound
in~\eqref{eq:width} and completes Theorem~\ref{thm:main}.

\section{Initial width and a budget of resets}\label{sec:resets}
Consider now a device with $n$ physical qubits and permission to
reset at most $J$ individual qubits to $\ket0$ in total. Between
noise layers, arbitrary unitaries may be interleaved with scheduled
resets, so the controller can decode, reset syndrome qubits, and
re-encode before the next layer. Each reset discards its input. There
is no additional store for measurement outcomes.

\begin{corollary}\label{cor:reset}
Put $L=k+\log(T/\eps)$ with the parameters of
Theorem~\ref{thm:main}. There are constants $0<c<C$ depending only
on $p,\eps_0$ such that success requires
\[
                     n\ge cL,\qquad n+J\ge cTL,
\]
and is possible whenever $n\ge CL$ and $n+J\ge CTL$.
\end{corollary}
\begin{proof}
A no-reset device with $n+J$ initial qubits can simulate the protocol.
Swap each qubit to be reset with an unused blank and never touch the
old contents again. Phase noise preserves blanks, and independent
noise on the discarded contents cannot affect the active memory.
Theorem~\ref{thm:main} gives the second necessary inequality.

For the first, every noise layer on the $n$ active qubits contains a
fully dephasing component of weight $q^n$. If the component occurs
even once, the terminal state is separable across the references
and output. Thus
\[
 \eps\ge (1-2^{-k})[1-(1-q^n)^T]\ge \tfrac12(1-e^{-Tq^n}).
\]
It follows that $Tq^n\le-\ln(1-2\eps)\le 2\eps/(1-2\eps_0)$.
Together with $n\ge k$ this gives $n=\Omega(L)$.

For sufficiency use the code of~\eqref{eq:m}. The initial block must
fit, and each later block needs $m-k$ blanks. Once the unused qubits
run out, reset previously used syndrome bits as needed. The conditions
$n\ge m$ and $n+J\ge k+T(m-k)$ suffice. Since $m=O_{p}(L)$, the
claimed sufficient inequalities follow.
\end{proof}

There is also a one-qubit version for general entropy removal. Allow
memory-only channels between layers, with every retained register
still subject to the prescribed noise. If their total downward
changes in $S(A)$ are at most $B_T$, then~\eqref{eq:cap} has
$n+B_T$ in place of $n$ as an upper bound. Give all discarded
environments to $E$ in the proof. Their additional mutual information
increments are nonnegative, so~\eqref{eq:leaksum} still holds for the
noise layers alone. For any fixed target $\F>1/2$ we obtain
\[
                  n+B_T\ge (q/b)T\log(aT/2).
\]
This statement bounds changes in reduced entropy. It does not assign
an energy cost to a physical reset.

\section{Distance to separability before decoding}\label{sec:distance}
A memory may retain correlations even when it is hard to extract a
Bell pair. To compare directly with the upper bound in~\cite[Theorem~5.2]{BGH},
let $R$ again be a single qubit and set
\[
 \delta(\rho_{RA})=
 \inf_{\sigma\in\Sep(R:A)}\tfrac12\norm{\rho_{RA}-\sigma}_1 .
\]

\begin{proposition}\label{prop:distance}
In the no-reset model, if the state after $T$ noise layers satisfies
$\delta(\rho_{RA})\ge u$ for a fixed $u>0$, then
$T=O_{p,u}(n/\log n)$.
\end{proposition}
\begin{proof}
At every preceding step the distance is at least $u$, by contractivity
of trace distance and preservation of separability under channels
on $A$. Repeat the construction of~\eqref{eq:Omega} with
$s=\lceil16/u\rceil$. Trace out $R_s,E$ and all the $G_i$. This
leaves a symmetric extension on $A R_0\cdots R_{s-1}$. Its $A R_0$
marginal $\sigma$ has trace distance at most $s\sqrt{2D_0}$ from
the original $AR$ state.

By the one-sided finite quantum de Finetti bound~\cite{CKMR} in the
form of~\cite[Lemma~D.2]{FR}, $\delta(\sigma)\le 2(\dim R)^2/s=8/s$.
Here the system being extended is the small reference qubit.
Consequently
\[
 u\le s\sqrt{2D_0}+8/s,\qquad D_0\ge u^2/(8s^2).
\]
This replaces Lemma~\ref{lem:full}. The spectral cutoff and
interpolation argument now yield~\eqref{eq:key} with constants
depending only on $p,u$. Equation~\eqref{eq:jensen} concludes the proof.
\end{proof}

The Hilbert--Schmidt norm is bounded above by the trace norm. Thus
the same upper bound holds for any fixed positive Hilbert--Schmidt
distance from separability. For the half-trace distance, every fixed
threshold $u<1/2$ is attainable on the stated time scale. A decoder
achieving overlap $F$ certifies $\delta\ge F-1/2$ by the Bell test.

\section{Discussion}
A classical record and a protected qubit behave differently under the
same physical noise. A classical record can remain diagonal and cost
no further entropy. A qubit can also have a diagonal reduced state,
as one half of a Bell pair does. In this case the relevant cost is
the information that the next environment gains about the reference.
Tracking the entropy of the memory alone would miss that cost.

The results leave several quantitative questions open. The constants
in~\eqref{eq:constants} deteriorate rapidly as the target overlap
approaches $1/2$. A sharper inequality between coherence and leakage
could give useful finite-width limits. It would also be useful to
know how much independence is needed in~\eqref{eq:flags}. For example,
if the same random flip acts on two qubits, $Z\otimes Z$ is a scalar
on the span of $\ket{01},\ket{10}$. This subspace preserves a qubit
indefinitely, even though each individual carrier has the prescribed
phase-flip rate. Any extension to correlated noise has to exclude
such a mechanism or account for it explicitly.

\appendix
\section{Bounded gate sizes during storage}\label{app:local}
A global decoder can process an entire repetition block between two
noise layers. This appendix gives a different construction in which
correction is deferred until the final readout. It uses the usual
history of repetition-code checks and the path-counting approach to
decoding~\cite{DKLP,Vodola}. We include the details because all the
records must fit inside the initial memory.

\begin{proposition}\label{prop:gates}
Assume ideal encoding before storage and ideal terminal decoding.
Take $T\ge 1$ and $0<\eps<1/2$.
For $0<p<1/300$, parallel layers of disjoint one- and two-qubit
gates suffice to store one qubit for $T$ rounds with infidelity at
most $\eps$ using $O_p(T\log(T/\eps))$ initial qubits.
For every fixed $0<p<1/2$, the same upper bound holds with gate
arity bounded by a constant depending on $p$.
\end{proposition}

\subsection{Writing the checks}
Start with the $m$-site repetition code of Section~\ref{sec:repetition}.
Run $J$ cycles. For each cycle reserve $m-1$ previously unused
$\ket0$ qubits. Ancilla $i$ records the $X$-basis parity of data
sites $i$ and $i+1$. One cycle consists of the following four layers,
each followed by independent phase noise on every qubit.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Apply a Hadamard gate to each new ancilla.
\item Use ancilla $i$ as a CNOT control with data site $i$ as target.
\item Use the same control with data site $i+1$ as target.
\item Apply a Hadamard gate to each of these ancillas.
\end{enumerate}
Within each layer all gates are disjoint. An $X$-basis target of a
CNOT contributes its eigenvalue to the relative phase of the control.
For any fixed fault pattern the two data strings in the logical
superposition remain complementary. Each sign is reversed on the
complementary string, so the product of the two sampled signs is the
same, even if data flips intervene. The final Hadamard stores the
parity in the computational basis. A phase flip on that ancilla
after one of the first three layers toggles its reported parity.
Once written, the record is unaffected by further phase flips.
No intermediate measurement is needed.

\subsection{Decoding the record}
Let $s_{u,i}$ be the stored check at position $i$ in cycle $u$. Set
$s_{0,i}=0$ and append the ideal parity row $s_{J+1,i}$ measured
during terminal decoding. In the detector graph, vertex $(u,i)$
records the difference $s_{u,i}\oplus s_{u-1,i}$ for
$1\le i<m$ and $1\le u\le J+1$. Columns $0$ and $m$ are unmeasured
boundaries. An edge in Table~\ref{tab:edges} toggles its measured
endpoints. A data flip affects all later samples of that site, so
only the first changed sample on each side contributes a difference.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Phase flip in cycle $u$ & Endpoints of the edge\\
\midrule
Data $j$ after layer 1 & $(u,j-1)$ and $(u,j)$\\
Data $j$ after layer 2 & $(u,j-1)$ and $(u+1,j)$\\
Data $j$ after layer 3 or 4 & $(u+1,j-1)$ and $(u+1,j)$\\
Ancilla $i$ after layer 1, 2 or 3 & $(u,i)$ and $(u+1,i)$\\
\bottomrule
\end{tabular}
\caption{A flip between the two CNOT layers gives a diagonal edge.
One check samples the flipped bit in this cycle and the other in
the next.}\label{tab:edges}
\end{table}

Merge parallel edges by parity. The resulting events are independent
because they involve disjoint sets of faults. At most three original
faults contribute to any edge, so each merged edge has probability
at most $3p$. The graph has maximum degree six.

Choose a minimum-cardinality edge set with the observed vertex
parities, allowing arbitrary boundary parities. For site $j$, the
parity of actual edges crossing between columns $j-1$ and $j$ is the
net data flip on that site. Use the corresponding parity of the
chosen edges as the correction. The symmetric difference of actual
and chosen edges has even degree at all measured vertices. Consequently
the crossing parity of the difference is the same at every cut.
If the logical correction fails, that parity is odd. Decomposing
the difference into cycles and boundary-to-boundary paths then
gives a simple left-to-right path of length $l\ge m$.
At least half its edges are faulty. Otherwise toggling the path would
preserve every measured parity while reducing the size of the correction.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(296,109)
\small
\put(18,72){\makebox(0,0)[r]{$u=1$}}
\put(18,44){\makebox(0,0)[r]{$2$}}
\put(18,16){\makebox(0,0)[r]{$3$}}
\put(38,93){\makebox(0,0){$0$}}
\put(80,93){\makebox(0,0){$1$}}
\put(122,93){\makebox(0,0){$2$}}
\put(164,93){\makebox(0,0){$3$}}
\put(206,93){\makebox(0,0){$4$}}
\put(248,93){\makebox(0,0){$5$}}
\put(272,93){\makebox(0,0)[l]{column}}
{\color{black!53}
\multiput(38,16)(0,28){3}{\line(1,0){210}}
\multiput(80,16)(42,0){4}{\line(0,1){56}}
\multiput(38,72)(42,0){5}{\line(3,-2){42}}
\multiput(38,44)(42,0){5}{\line(3,-2){42}}}
{\color{link}\linethickness{1.8pt}
\put(38,72){\line(1,0){42}}
\put(80,72){\line(3,-2){42}}
\put(122,44){\line(1,0){42}}
\put(164,44){\line(3,-2){42}}
\put(206,16){\line(1,0){42}}}
\multiput(80,16)(42,0){4}{\circle*{4}}
\multiput(80,44)(42,0){4}{\circle*{4}}
\multiput(80,72)(42,0){4}{\circle*{4}}
\multiput(38,16)(0,28){3}{\color{white}\circle*{6}\color{black}\circle{6}}
\multiput(248,16)(0,28){3}{\color{white}\circle*{6}\color{black}\circle{6}}
\end{picture}
\caption{The detector graph for five data qubits and two cycles. The
third row comes from the final readout. Open circles mark unmeasured
boundaries. The highlighted path crosses every cut once. Toggling it
preserves every measured parity and reverses the logical correction.}
\label{fig:path}
\end{figure}

\clearpage
\subsection{Counting paths}
Figure~\ref{fig:path} shows a shortest possible crossing.
At most $2(J+1)5^{l-1}$ simple paths of length $l$ start on the left
boundary. The first step has at most two choices, and subsequent steps
cannot immediately backtrack. The probability that a given path has
at least half its edges faulty is at most $2^l(3p)^{l/2}$. Summing
over lengths and putting $z=10\sqrt{3p}$ gives
\[
 \Prob(\text{logical failure})\le
 \frac{2(J+1)}5\,\frac{z^m}{1-z}\qquad (z<1).
\]
For $p<1/300$, taking $m=O_p(\log(J/\eps))$ suffices.
The width is $m+J(m-1)$ for $4J$ noise layers. For an arbitrary
duration $T$ use $J=\lceil T/4\rceil$, stop at $T$, and absorb the
remaining channel into the unrestricted terminal decoder.

\subsection{Larger fixed gates}
For other fixed $p<1/2$, choose an odd constant $s$ with
$\Prob(\mathrm{Bin}(s,p)>s/2)<1/300$. Use an inner repetition
code with $\ket{+}\mapsto\ket{+}^{\otimes s}$ and
$\ket{-}\mapsto\ket{-}^{\otimes s}$. A majority of physical
flips exchanges the two logical $X$-basis vectors and acts as a
logical $Z$.

Each outer gate decodes its incoming inner blocks, stores their
labels, applies the desired operation, and re-encodes its active
output wires using new blanks. The entire operation is one unitary
on at most $4s-2$ qubits for a two-input gate. Idle active wires
receive the corresponding implementation of the identity. A new
$\ket0$ ancilla may be supplied directly from the initial reserve.
Completed records can be output in the computational basis.
At most $2m-1$ active wires require protection in any layer.
Independent inner blocks and rounds produce independent logical
phase flips, and the extra width is $O_p(Jm)$. This proves
Proposition~\ref{prop:gates}. The construction does not establish
two-qubit achievability for every $p$ or include the cost of noisy
endpoint operations.

\section*{Provenance}
Aiden Smith posed the research questions and directed the investigation.
OpenAI Codex was used to develop the mathematical arguments, draft the
manuscript, search the literature and perform mathematical and numerical
checks. The proofs have not been formally verified.

\end{document}